\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=25mm,bottom=26mm,headheight=14pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,booktabs,microtype,fancyhdr,xcolor,needspace,graphicx}
\usepackage[small,compact]{titlesec}
\usepackage{hyperref,bookmark}
\definecolor{ink}{HTML}{163957}
\definecolor{sea}{HTML}{0B615F}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdftitle={Local prediction and coexistence of Liouville sign patterns},pdfauthor={Brice Pouly},
 pdfsubject={Conditional sign laws on logarithmically weighted intervals},
 pdfkeywords={Liouville function, sign patterns, local prediction, entropy decrement, multidimensional Szemeredi theorem},
 pdfdisplaydoctitle=true,bookmarksnumbered=true,pdfstartview=FitH}
\titleformat{\section}{\normalfont\large\bfseries}{\thesection}{.65em}{}
\titlespacing*{\section}{0pt}{2.4ex plus .6ex minus .3ex}{1.1ex plus .25ex}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}{\thesubsection}{.65em}{}
\titlespacing*{\subsection}{0pt}{1.95ex plus .5ex minus .2ex}{.75ex plus .2ex}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\I}{\mathcal I}
\newcommand{\Y}{\mathcal Y}
\newcommand{\A}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\V}{\mathcal V}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\ep}{\varepsilon}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}}
\newcommand{\hexag}[1]{\mbox{\href{https://hexagonmath.org/pdf/#1}{Hexagon #1}}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\newcommand{\subhead}[1]{\par\addvspace{.5\baselineskip}\Needspace{3\baselineskip}\noindent\textbf{#1.}\enspace}
\newcommand{\Sect}[1]{Section~\ref{#1}}
\newcommand{\Thm}[1]{Theorem~\ref{#1}}
\newcommand{\Lem}[1]{Lemma~\ref{#1}}
\newcommand{\Prop}[1]{Proposition~\ref{#1}}
\newcommand{\Cor}[1]{Corollary~\ref{#1}}
\hypersetup{pdfinfo={DOI={10.5281/zenodo.25165500}}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Local prediction and coexistence of Liouville sign patterns}{top}
\begin{center}
{\fontsize{17.8}{21}\selectfont\bfseries Local prediction and coexistence\\[2pt]
of Liouville sign patterns\par}
\vspace{.7em}
{\large Brice Pouly\par}
\vspace{.32em}
{\small\itshape Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Consider the Liouville signs at $k\ge2$ fixed, pairwise nonproportional
affine forms with positive integer leading coefficients. Partition windows
of divergent harmonic mass into blocks whose boundaries have negligible
weight at every fixed distance. In each block one may choose a site to
hide and fit any function of the other signs. For every rational
$0<\ep<1$ there is a computable $c(k,\ep)>0$ such that the normalised
harmonic weight of blocks with optimal error at most $c(k,\ep)$ has
limit superior at most $\ep$. This threshold is independent of the
coefficients. In almost every limiting block law, each projection onto
at least two sites gives every word of positive mass a neighbour of
positive mass. With the same bound on exceptional weight, at least
$2k$ words coexist above a computable mass threshold depending on
the forms and $\ep$. For two sites the limiting block correlation is
dominated in convex order by the uniform law on $[-1,1]$, so the mean
error has limit inferior at least $1/4$. We compare block laws with
ergodic component laws and use two finite configurations to control
single changes of sign.
\end{abstract}

\section{Two ways to change one sign}\label{intro}
Write $\lambda(m)=(-1)^{\Omega(m)}$, counting prime factors with multiplicity.
Imagine a table with one row per integer $n$ and four columns
\begin{equation}\label{four}
 \lambda(n),\qquad \lambda(n+1),\qquad
 \lambda(3n+1),\qquad \lambda(3n+2).
\end{equation}
Hide the first column. Can its entries be recovered from the other three?
If the same triple occurs with both initial signs, any rule must make a
mistake. A rule fitted separately on successive blocks has more freedom.
Two rows that force a mistake on the whole interval might lie in different
blocks.

All sixteen rows in \eqref{four} have positive lower logarithmic frequency
on long windows \cite[Corollary~1.2]{quartic}. Even uniform frequencies
on the whole window would leave the local question open. The uniform
law on the cube is the average of the two uniform laws obtained by fixing
the product of the four signs. Within either law, any three signs determine
the fourth.

We allow the observer to examine a whole block before choosing both
the hidden column and the rule. We also ask a second question. Given a
row of positive limiting frequency within a block, can one change just
one entry and retain positive frequency? In the first question the column is prescribed
and the other entries can be chosen. In the second the row is prescribed
and the column can be chosen.

\subsection{Blocks and their laws}
Fix $k\ge 2$ and let $K=\{0,\ldots,k-1\}$. Our forms are
\begin{equation}\label{forms}
 L_j(n)=a_jn+b_j,\qquad a_j\in\N_{>0},\quad b_j\in\Z,\qquad
 b_j/a_j\ne b_l/a_l\quad (j\ne l).
\end{equation}
Set $A_j(n)=\lambda(L_j(n))$ and $A(n)=(A_j(n))_{j\in K}$, with arbitrary
signs for nonpositive arguments. Write $\A=\{-1,1\}$ and let $\Delta_K$
be the simplex of probability laws on $\A^K$.

All limits in $I$ are along an arbitrary sequence of windows
$I=(U,V]\cap\Z$, $1\le U<V$, with
\[
 H_I=\sum_{n\in I}\frac1n\longrightarrow\infty,\qquad
 \mu_I(n)=\frac1{nH_I}\quad(n\in I).
\]
Partition $I$ into nonempty integer intervals $J\in\cB_I$. Write
$\partial\cB_I$ for the set of their first and last integers. The sole
restriction on the partitions is that for each fixed $d\in\N$,
\begin{equation}\label{border}
 \mu_I\{n\in I:\operatorname{dist}(n,\partial\cB_I)\le d\}=o(1).
\end{equation}
In particular the cuts may depend on the signs. For instance, consecutive
blocks of a common length tending to infinity, with a possible shorter
final block, satisfy \eqref{border}. Each fixed offset from a cut runs
through at most two residue classes apart from the endpoints. On a
class of step $m$ the sum of reciprocal weights is at most $1/U+H_I/m$
by monotonicity.

For a function $F$ of $n$ put $\langle F\rangle_J=H_J^{-1}\sum_{n\in J}F(n)/n$.
Define
\begin{equation}\label{sampling}
 \rho_J(v)=\langle\ind_{\{A=v\}}\rangle_J,\qquad
 \Pi_I=\sum_{J\in\cB_I}\frac{H_J}{H_I}\,\delta_{\rho_J}.
\end{equation}
Sampling $n$ from $\mu_I$ and reporting the law of its block produces
$\Pi_I$. We call any weak limit $\Pi$ of these probability measures a
\emph{distribution of limiting block laws}. We write $\rho$ for a law
sampled from $\Pi$. Compactness of $\Delta_K$ guarantees subsequential
limits.

\subsection{Prediction and coexistence}
For $i\in K$, write $(\sigma_i,u)$ for the word with sign $\sigma$ at $i$
and remaining entries $u$. The optimal
error at site $i$ is
\begin{equation}\label{risk}
 e_i(\rho)=\min_{P:\A^{K\setminus\{i\}}\to\A}
       \rho\{v:v_i\ne P(v_{-i})\}
   =\sum_u\min\{\rho(+_i,u),\rho(-_i,u)\}.
\end{equation}
For instance, a class of total mass $0.22$ split as $0.17$ and $0.05$
forces an error of $0.05$. Summing these minority masses gives the formula. If mass can be
split, $2e_i$ is the largest total mass of endpoints in pairs differing at
$i$ alone. The table sees $u$ at prediction time. Its choice may depend
on the entire block, and it is used for every row of that block.
Write $e_*(\rho)=\min_{i\in K} e_i(\rho)$ for the error when the
observer also chooses which site to hide.

\begin{theorem}[A prescribed site]\label{predth}
For each rational $0<\ep<1$ there is a computable positive integer
$N=N(k,\ep)$ such that every fixed list \eqref{forms} and every sequence
satisfying \eqref{border} obey
\begin{equation}\label{predlim}
 \limsup_I\sum_{J:\,e_*(\rho_J)\le 1/(2N)}
                 \frac{H_J}{H_I}\le\ep .
\end{equation}
In particular, $e_i(\rho)>0$ for every $i$, for $\Pi$-almost every $\rho$.
\end{theorem}

The integer $N$ is independent of the coefficients. The list is fixed
before $I$ tends to its limit. The proof gives no uniform rate of approach
and the finite search defining $N$ grows very rapidly.

Two words are neighbours if their Hamming distance is one. For
$F\subseteq K$ write $\rho_F$ for the marginal on $F$. Denote the masses
of $\rho$ in nonincreasing order, including zeros, by $p_{(1)},p_{(2)},\ldots,p_{(2^k)}$.

\begin{theorem}[A prescribed word]\label{wordth}
For every $\Pi$ as above, the following hold for $\Pi$-almost every $\rho$.
Every one-site marginal is balanced. For each $F\subseteq K$ with $|F|\ge2$,
every word of positive $\rho_F$-mass has a neighbour of positive
$\rho_F$-mass. In particular $|\supp\rho_F|\ge 2|F|$.

For each rational $0<\ep<1$ there is a computable $\delta>0$ depending
on the forms and $\ep$ such that
\begin{equation}\label{masslim}
 \limsup_I\sum_{J:\,p_{(2k)}(\rho_J)\le\delta}\frac{H_J}{H_I}\le\ep .
\end{equation}
\end{theorem}

Thus at least eight words in \eqref{four} have substantial mass together
outside a small exceptional family of blocks. Their identities may vary.
The coordinate that changes in \Thm{wordth} can depend on the word.
A prescribed context need not admit both signs under these conclusions.

\begin{theorem}[Two sites]\label{twoth}
For $k=2$ the law of $c(\rho)=\sum_{a,b=\pm1}ab\,\rho(a,b)$ under any
$\Pi$ is dominated in convex order by the uniform law on $[-1,1]$.
In particular, for $0<t\le1/4$,
\begin{equation}\label{pairbounds}
 \liminf_I\sum_J\frac{H_J}{H_I}\,e_*(\rho_J)\ge\frac14,\qquad
 \limsup_I\sum_{J:\,e_*(\rho_J)\le t}\frac{H_J}{H_I}\le4t .
\end{equation}
One may take $\delta=\ep/8$ in \eqref{masslim} for the four words.
\end{theorem}

Convex order means that every continuous convex test has expectation
at most its uniform average, as in \eqref{pairineq}. For two forms,
the blocks in which some word has mass at most $1/160$ have upper
limiting weight at most $5\%$. For a list of $k$ forms we can test
all pairs at once. At the threshold $\ep/(8\binom{k}{2})$ the upper
limiting weight of blocks failing any of these tests is at most $\ep$,
by the union bound.

\subsection{Prescribing a site and prescribing a word}\label{seven}
For three sites, six words of mass at least $\delta$ force $e_i\ge\delta$
for each $i$, since there are only four visible contexts. At four sites
the two qualitative assertions separate even for balanced marginals.

\subhead{All directions occur}
Code signs by bits. Give seven words the following masses and all other
words mass zero.
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Word & 0000 & 0001 & 1000 & 0100 & 0011 & 1110 & 1111\\
$12$ times its mass & 1 & 1 & 2 & 2 & 2 & 1 & 3\\
\bottomrule
\end{tabular}
\end{center}
Each column has mass $1/2$ on each bit, all two-column projections are
full and the errors are $(1/12,1/12,1/12,1/6)$. Every word has a
neighbour. However, $1110$ and $1111$ form a component by themselves.
Deleting the last bit leaves $111$ isolated. This is the obstruction
used in the proof of the $2k$ bound.

\subhead{Every projection has neighbours}
Take three independent fair signs $x,y,z$ and append their majority
$M=(x+y+z-xyz)/2$. The eight words have equal mass. Every pair
projects onto the full square. A triple gives either the full cube or
the cube with two opposite vertices removed, since two equal inputs
force the majority. In the full word one can flip a minority input, or
any input if all agree, while keeping $M$ fixed. Thus every projection
onto $F$ with $|F|\ge2$ has at least $2|F|$ words and no isolated word.
The errors are $(1/4,1/4,1/4,0)$. Indeed, a hidden input is undetermined
exactly when the other two inputs agree, whereas the majority is always
determined.

\subsection{Previous results and the argument}
\subhead{Counting words}
Matom\"aki, Radziwi\l\l\ and Tao \cite[Proposition~2.9(i)]{MRT}
obtained at least $k+5$ consecutive words of positive upper density
for $k\ge3$. Tao and Ter\"av\"ainen \cite[Remark~1.12 and
Corollary~7.2]{TT} obtained at least $2k+8$ of positive upper logarithmic
density for $k\ge4$ and positive lower density for all sixteen at $k=4$.
Frantzikinakis and Host \cite[Theorem~1.2]{FH} and Matom\"aki,
Radziwi\l\l, Tao, Ter\"av\"ainen and Ziegler \cite[Theorem~1.9]{MRTTZ}
gave stronger growth bounds as $k$ increases. Our $2k$ words must
carry substantial mass together in the same block for each fixed list
of forms. Their identities may change with the block.

\subhead{What the observer sees}
Ter\"av\"ainen \cite[Theorem~2.6]{Tera} bounds a fixed multiplicative
correlation away from modulus one on ordinary prefixes.
Ter\"av\"ainen and Walker \cite[Theorem~1.8]{TW} treat logarithmic
averages over a fixed convex Bohr set for products of $k>3$ real
$1$-bounded multiplicative functions on affine forms, with one function
non-pretentious. In the majority example each
correlation of $M$ with a single Walsh monomial in $x,y,z$ has modulus
at most $1/2$, although the table is exact.
McNamara \cite[Theorem~1.12]{McN} takes a local supremum over a finite
family of sequences of subquadratic word growth evaluated at the local
offset $h$. Here even a copy rule can return $\lambda(n+h+1)$, which
depends on the starting point $n$. Finiteness of the list of tables
gives no such complexity bound. Predicting a pair product from the past
of the product process \cite[Theorem~1.1]{pairs} uses a different observation.

Even a quantitative whole-window estimate can be silent on every
individual block. For $I=(X,X^2]$ and blocks of length
$\lfloor\sqrt X\rfloor$ with a possible final fragment, \eqref{border}
holds while $\max_J H_J\le X^{-1/2}$. The width required for the
two-point estimate of Hughes \cite[Theorem~1.2]{Hughes} can therefore
fail on all these blocks.

\subhead{From the mean to the distribution}
The affine-line construction of \cite[Lemma~3.1]{quartic} already
supplies shift, shear and dilation invariance and orthogonality at
distinct times. Indeed, putting $M=\lcm_j a_j$ and $r_j=M b_j/a_j$,
one has $\lambda(Mn+r_j)=\lambda(M/a_j)A_j(n)$ for positive arguments.
Preserving a whole-window law gives a convex comparison for a single
block by Jensen's inequality. For many blocks the dispersion of their
laws matters, as the opening example shows. \Prop{transferprop} compares
these laws first with the component laws of the original process and
then with those of one stationary array. The proof uses the entropy
decrement of Tao \cite[Section~3]{Tao} and Tao and Ter\"av\"ainen
\cite[Section~3]{TT} inside ergodic components, followed by a progression
of primes from Green and Tao \cite[Theorem~1.2]{GT}.

Matom\"aki, Radziwi\l\l\ and Tao \cite[Corollary~2.8 and proof of
Proposition~2.9(i)]{MRT} use persistence of a run and a finite-state
argument for a unique right extension. Here the hidden site may be
interior and the forms may have different slopes. Two configurations
from the multidimensional Szemer\'edi theorem address these issues.
A rectangle separates first changes (\Sect{neigh}). A corner turns
exact prediction on many slopes into a finite-memory rule for the
target alone, with memory independent of the coefficients (\Sect{pred}).
We give consequences for nearby integers and a rotation example in
\Sect{conseq}. In \Sect{product} we prove \Thm{twoth} and use the
same comparison for \eqref{four}. Preserving just the product of the
three visible signs gives a mean matched mass of at least $1/6$ in
the limit inferior.

\section{Transferring the distribution of block laws}\label{transfer}

Put $M=\lcm_j a_j$ and $r_j=M b_j/a_j$. On arrays of signs
$X=(X_j(h))_{j\in K,\,h\in\Z}$ consider the commuting maps
\[
 (SX)_j(h)=X_j(h+1),\qquad (QX)_j(h)=X_j(h+r_j).
\]
We write $X(h)$ for the vector at time $h$. For an $S$-invariant law
$\nu$ let $\I_S$ denote the invariant $\sigma$-field and put
$p(X)=\Law_\nu(X(0)\mid\I_S)$. Thus $p(X)$ is a random element of $\Delta_K$.

Along a subsequence giving $\Pi$, pass to a further subsequence on
which the process $(A(n+h))_{h\in\Z}$ for $n\sim\mu_I$ has a limiting
law $\xi$. It is stationary by the translation estimate below. Sample
a shift-ergodic component of $\xi$ according to its decomposition and
take its time-zero word law. Denote the distribution of this random
law on $\Delta_K$ by $\Lambda$. We always use a common subsequence
for $\Pi$ and $\xi$.

\Needspace{12\baselineskip}
\begin{prop}[Convex comparison]\label{transferprop}
For each such pair $(\Pi,\xi)$ there is an $S$- and $Q$-invariant law $\nu$ such that
\begin{equation}\label{ortho}
 \E_\nu X_j(h)X_j(h')=0\qquad (j\in K,\ h\ne h')
\end{equation}
and for all continuous convex $\Phi:\Delta_K\to\R$ and $s\in\Z$,
\begin{equation}\label{transferineq}
 \int\Phi\,d\Pi \le \int\Phi\,d\Lambda
   \le \E_\nu\Phi(p(X))=\E_\nu\Phi(p(Q^s X)).
\end{equation}
For all $s,y\in\Z$, the conditional law of $(X_j(y+r_js))_{j\in K}$
given $\I_S$ is $p(Q^s X)$. One may in addition arrange that $\nu$ is
invariant under $X_j(h)\mapsto X_j(dh)$ for every integer $d\ge1$.
\end{prop}

Affine tests and their negatives give equality of the three barycentres.
Convex tests compare the dispersion around this common mean. We use
dilation invariance only in \Sect{product}. The comparison holds for any sublist by composing $\Phi$ with the
linear map taking a marginal. An example of a useful convex function
is $(1-Ne_i)_+=\max(1-Ne_i,0)$, since $e_i$ is a minimum of linear
functions. Controlling the mean of $e_i$ alone would allow a positive
fraction of blocks with zero error.

\subsection{The label of the sampled block}
For $n\sim\mu_I$ along this subsequence take the joint law of
\begin{equation}\label{marked}
 \big((A(n+h))_{h\in\Z},\ (n\bmod p)_{p\ \mathrm{prime}},\ R=\rho_{J(n)}\big),
\end{equation}
where $J(n)$ is the block of $n$. Pass to a further weak limit $\mu$ in
this compact metrizable space. Let $T$ shift the sequence to the left,
add one to every residue and fix the label $R$. Translating the weights
by one has $\ell^1$ cost $O(1/H_I)$, including the endpoints. The label
changes on a set of mass $o(1)$ by \eqref{border}. Hence $\mu$ is
$T$-invariant.

Write $F_j$ for the sign at site $j$ and time zero, $Y_p$ for the residue
coordinate, and $\mu=\int\mu_\omega\,d\zeta(\omega)$ for the ergodic
decomposition. Define
\[
 \sigma_{\omega,t}=\Law_{\mu_\omega}\big((F_j\circ T^{r_jt})_{j\in K}\big)
 \qquad(t\in\Z).
\]
Forgetting the residues and $R$ projects each ergodic component to
an ergodic process, and the mixture projects to $\xi$. Uniqueness of
ergodic decomposition gives $\Law_\zeta(\sigma_{\omega,0})=\Lambda$.

In \eqref{marked} the conditional law of $A(n)$ given $R$ equals $R$.
Testing each word against continuous functions of $R$ passes this
identity to $\mu$. Since $R$ is invariant, it is constant on almost every
component and
\begin{equation}\label{Jensen1}
 R=\E_\zeta(\sigma_{\omega,0}\mid R),\qquad
 \int\Phi\,d\Pi\le \E_\zeta\Phi(\sigma_{\omega,0})=\int\Phi\,d\Lambda.
\end{equation}
This is the only step using the partition. All finite lists of the $Y_p$
are uniform on the corresponding products under almost every
$\mu_\omega$. Addition of one acts as a single cycle on each such
product by the Chinese remainder theorem.

\subsection{An identity in distribution on a prime slice}
For partial division maps see Sawin \cite[Definition~1.1]{Sawin}
and \cite[Section~2.1]{pairs}. For a related construction using
progressions with prime steps see Frantzikinakis and Host
\cite[Proposition~3.9]{FH}. Here we need the distribution of the
component laws after division.

For $p\equiv1\pmod M$ prime put $t_p=(p-1)/M$ and let
$\sigma^{[p]}_{\omega,t_p}$ be the law defining $\sigma_{\omega,t_p}$
conditioned on $Y_p=0$ under $\mu_\omega$. If $\check\rho$ is the image
of $\rho$ under simultaneous sign reversal, we claim that
\begin{equation}\label{slice}
 \Law_\zeta(\sigma_{\omega,0})
     =\Law_\zeta\big(\check{\sigma}^{[p]}_{\omega,t_p}\big).
\end{equation}
The left side is $\Lambda$. To retain this distribution we compare
whole processes before taking a time-zero marginal.

On the slice $Y_p=0$ consider the process
\[
        \big((-F_j\circ T^{r_jt_p+ph})_{j\in K}\big)_{h\in\Z}.
\]
Under the conditional measure $\mu(\,\cdot\mid Y_p=0)$ it has the same
law as $((F_j\circ T^h)_j)_{h\in\Z}$ under $\mu$. Indeed, at $n=pm$,
\begin{equation}\label{identity}
 L_j(pm+r_jt_p+ph)=p L_j(m+h).
\end{equation}
The sign of $\lambda(p)$ cancels the leading minus. In testing a fixed
cylinder the finitely many exceptional arguments cost $o(1)$. The
factor $p$ for conditioning changes $1/(pm)$ to $1/m$, and replacing
$(U/p,V/p]$ by $(U,V]$ costs $O(1+\log p)$ in unnormalised harmonic
mass. Here $p$ is fixed before the limit.

On the slice inside an ergodic component, $T^p$ is ergodic for the
conditional measure. The first $p$ translates of any $T^p$-invariant
subset of that slice are disjoint and their union is $T$-invariant
modulo null sets. The conditional measures on the slices retain the original
weights $d\zeta$ because every slice has probability $1/p$.
Both representations of the common process law are therefore mixtures
of ergodic process laws. Uniqueness of ergodic decomposition identifies
their distributions. Taking the time-zero marginal proves \eqref{slice}.
The original label was never transported through $n\mapsto pn$.

\subsection{Removing the conditioning}
Let $D_p(\omega)=\norm{\sigma^{[p]}_{\omega,t_p}-\sigma_{\omega,t_p}}_1$,
where the norm is the sum of absolute masses. We prove
\begin{equation}\label{entropy}
 \sum_{p\equiv1\pmod M}\frac{\E_\zeta D_p^2}{p}<\infty .
\end{equation}
For related stationary entropy-decrement estimates see Tao and
Ter\"av\"ainen \cite[Proposition~2.2]{TTS} and McNamara
\cite[Section~2.1]{McN}. We give the square-summability argument
within one component, using natural logarithms for entropy.
With $C=2+2\max_j|r_j|$, let $B_h$ consist of the vectors of all $k$
signs on $[-C2^h,C2^h)\cap\Z$, $h\ge0$. This contains every index
$r_jt_p+u$ with $2^h\le p<2^{h+1}$, $p\equiv1\pmod M$, $0\le u<p$.

For each residue $a$ take the representative $u_a\in[0,p)$ of $-a$.
Reading $B_h$ at indices $r_jt_p+u_a$, conditionally on $Y_p=a$,
gives the law $\sigma^{[p]}_{\omega,t_p}$. Applying the same reading
map to the unconditional block gives $\sigma_{\omega,t_p}$.
Data processing and Pinsker's inequality give
\begin{align*}
 I(B_h;Y_p)
  &=\frac1p\sum_{a\bmod p}
    D_{\rm KL}\!\left(\Law(B_h\mid Y_p=a)\,\middle\|\,\Law(B_h)\right)
      \ \ge\ \tfrac12 D_p(\omega)^2 .
\end{align*}
The reading map can vary with the summand. In particular every residue
pays for the same discrepancy.

Let $\Y_h=(Y_p)_{p<2^h}$. By independence of the residues, adding
previous residues to the conditioning can only increase the mutual
information with the next residue. Thus the chain rule gives
\[
 \sum_{2^h\le p<2^{h+1}} I(B_h;Y_p)
 \le H(B_h\mid\Y_h)-H(B_h\mid\Y_{h+1}).
\]
The two halves of $B_{h+1}$ are translates of $B_h$.
Translation permutes the values of $\Y_{h+1}$ bijectively, so
$H(B_{h+1}\mid\Y_{h+1})\le2H(B_h\mid\Y_{h+1})$.
Writing $u_h=2^{-h}H(B_h\mid\Y_h)$ now gives
\[
 \sum_{\substack{2^h\le p<2^{h+1}\\p\equiv1\pmod M}}
       \frac{D_p(\omega)^2}{p}\le 2(u_h-u_{h+1}).
\]
Sum over $h$ and integrate in $\omega$, using $u_0\le2Ck\log2$.
This proves \eqref{entropy}.

\subsection{One array for all the slopes}\label{arraybuild}
For $0<\eta<1$, call $p\equiv1\pmod M$ good if $\E_\zeta D_p\le\eta$.
The remaining primes in this class have summable reciprocals by
\eqref{entropy}. Good primes have positive upper relative density among
the primes. Otherwise partial summation would give reciprocal sum
$o(\log\log x)$ up to $x$, whereas the prime number theorem in the
fixed progression gives $(1/\varphi(M)+o(1))\log\log x$ for the class.
Green and Tao \cite[Theorem~1.2]{GT} give progressions of good primes
of any prescribed length $W$. Their parameters $t_p$ have the form
$t+\ell q$, $1\le q\le W$, for some $t\in\Z$ and positive integer $\ell$.

Draw $\omega\sim\zeta$, $z\sim\mu_\omega$ and, independently, $q$
uniformly from $[W]=\{1,\ldots,W\}$. Initially take $v=1$ and form
\begin{equation}\label{array}
 X_j(h)=-F_j(T^{r_j(t+\ell q)+\ell v h}z).
\end{equation}
We will also use a positive integer $v$ of finite support, drawn
independently. The law is $S$-invariant by stationarity of $z$. Applying
$Q$ replaces $q$ by $q+v$, at total variation cost at most $\max v/W$,
where $\max v$ denotes the largest possible value.

For fixed integers $u\ne u'$, Tao's logarithmic two-point theorem
\cite[Theorem~1.2]{Tao} gives
\[
     \int F_j(T^u z)F_j(T^{u'}z)\,d\mu(z)=0 .
\]
The forms have equal positive slope and different intercepts. Take
$x=V$, $\omega(x)=V/U$ in that theorem and use $H_I=\log(V/U)+O(1)$.
A prescribed sequence of ratios can be used by passing to increasing
$V$ and extending the function elsewhere. All fixed pairs of indices
are covered simultaneously in $\mu$. Thus \eqref{ortho} already holds
for \eqref{array}, after integrating over $\omega,z$ for fixed $q,v$.
No estimate uniform in $\ell$ is needed.

For $H\ge1$ put $P_H(X)=H^{-1}\sum_{h=1}^H\delta_{X(h)}$. Conditional
on $\omega,q,v$, its expectation is $\check{\sigma}_{\omega,t+\ell q}$
by invariance of $\mu_\omega$. If $w_\Phi$ is a modulus of continuity
for $\Phi$ in $\ell^1$, then \eqref{Jensen1}, \eqref{slice} and Jensen
give
\begin{align}
 \int\Phi\,d\Lambda
 &\le \E_{\omega,q}\Phi(\check{\sigma}_{\omega,t+\ell q})
       +w_\Phi(\sqrt\eta)+2\norm{\Phi}_\infty\sqrt\eta\notag\\
 &\le \E\Phi(P_H(X))
       +w_\Phi(\sqrt\eta)+2\norm{\Phi}_\infty\sqrt\eta .\label{empirical}
\end{align}
Indeed, for each good prime the event $D_p>\sqrt\eta$ has probability
at most $\sqrt\eta$.

Let $\eta\downarrow0$, $W\to\infty$ and $\max v/W\to0$. Take any
subsequential weak limit $\nu$ of the array laws. It has both
invariances and \eqref{ortho}. For fixed $H$, $\Phi(P_H)$ is continuous
on the array space, so \eqref{empirical} passes to $\nu$. Only now let
$H\to\infty$. The ergodic theorem and bounded convergence give
$\int\Phi\,d\Lambda\le\E_\nu\Phi(p(X))$. Together with \eqref{Jensen1}
this gives the inequalities in \eqref{transferineq}. Since $Q$ commutes with $S$ and preserves $\nu$,
it preserves the invariant $\sigma$-field as a collection of sets. This
identifies the conditional law at slope $s$ as $p(Q^s X)$. A common
translation $y$ leaves it unchanged. All integer choices hold on one
set of full measure.

For the additional invariance, let $p_1,p_2,\ldots$ list the primes.
Take $v=\prod_{j=1}^R p_j^{u_j}$ with independent uniform exponents
in $\{0,\ldots,R-1\}$, let $R\to\infty$ and take $W>R^2\max v$.
For fixed $d\ge1$, multiplication by $d$ translates finitely many
exponents by fixed amounts once $R$ is large. The laws of $v$ and
$dv$ then have total variation distance $O_d(1/R)$. In \eqref{array}
this gives invariance under the dilation of time in the limit.
This proves \Prop{transferprop}.

\begin{cor}\label{balance}
The marginals of $p(X)$ are balanced $\nu$-almost surely, and those of
$\rho$ are balanced almost surely under both $\Pi$ and $\Lambda$.
\end{cor}
\begin{proof}
By \eqref{ortho} the squared $L^2(\nu)$ norm of
$H^{-1}\sum_{h=1}^H X_j(h)$ is $1/H$. Its limit is the conditional mean
of $X_j(0)$. Apply \eqref{transferineq} to
$\Phi(\rho)=|\sum_w w_j\rho(w)|$.
\end{proof}

\section{Finding a neighbour of a given word}\label{neigh}
The two finite arguments below use the following form of the
multidimensional Szemer\'edi theorem of Furstenberg and Katznelson
\cite{FK}, as stated in \cite[Theorem~10.3]{Gowers}. For a finite
configuration $E\subset\Z^m$ and $0<\beta<1$ there is an integer
$W$ such that every subset of $[W]^m$ of density at least $\beta$
contains $q+hE$ with $q\in\Z^m$ and a positive integer $h$.
For rational $\beta$ one can compute a suitable $W$ by enumerating
finite grids and all their subsets. For the configurations used here
$h<W$, so each test is finite and the theorem guarantees termination.

\subsection{The first change after a rectangle}
Relabel the sites in increasing order of $r_j$, subtract the smallest
$r_j$ from all the slopes, and write
\[
 0=d_0<d_1<\cdots<d_{k-1}=D.
\]
For arbitrary sequences $f_j:\Z\to\A$ consider the words
$U(x,s)=(f_j(x+d_js))_{j\in K}$.
For the persistence of a run when one exit is forbidden, see
Matom\"aki, Radziwi\l\l\ and Tao \cite[Corollary~2.8]{MRT}.
Here several sites may change together after one occurrence of $w$.
A rectangle lets us vary the first-change times with the row, as in
Figure~\ref{fig:lines}.

\begin{lemma}\label{rect}
Suppose for some $x_0,s_0\in\Z$ and positive integer $h$,
\begin{equation}\label{rectangle}
 U(x_0+hu,s_0+ht)=w
 \qquad(0\le u<D,\ 0\le t<k).
\end{equation}
If none of these $k$ rows contains a neighbour of $w$ at positions
$x_0+hu$ for $0\le u<L$, then $f_0(x_0+hu)=w_0$ for all $0\le u<L$.
\end{lemma}
\begin{proof}
Set $g_j(a)=f_j(x_0+d_js_0+ha)$. The intervals of integers
$[d_jt,d_jt+D-1]$ for $0\le t<k$ cover $[0,d_j(k-1)+D-1]$
without gaps because $d_j\le D$. Thus $g_j$ equals $w_j$ on this
whole interval. Let $\ell_j$ be the first $a\ge0$ with $g_j(a)\ne w_j$,
setting $\ell_j=+\infty$ if there is none.

Suppose $\ell_0<L$. The first departure from $w$ on row $t$ occurs at
\begin{equation}\label{envelope}
     m(t)=\min_{j\in K}(\ell_j-d_jt)\le \ell_0<L .
\end{equation}
Every finite term is at least $D$ on these rows. The lower envelope
of the finite lines has at most $k-1$ breakpoints. Indeed, at a tie for
the minimum the active slope strictly decreases from the left to the
right, and there are at most $k$ distinct slopes. Some $t$ among
$0,\ldots,k-1$ therefore gives a unique minimum. At position $m(t)$
only that coordinate has changed, producing the forbidden neighbour.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=.97\linewidth]{first-changes.pdf}
\caption{First departures for $d=(0,1,2,3)$ and $\ell=(10,10,11,13)$.
The minimum is attained twice on each of the first three rows.
On the last row site $3$ changes alone at $u=4$.}\label{fig:lines}
\end{figure}

\subsection{The cost of an isolated word}
For each $w$ let $w^{(j)}$ be its neighbour in direction $j$, and set
\[
 a_w(\rho)=\rho(w),\qquad b_w(\rho)=\sum_j\rho(w^{(j)}).
\]
We want to rule out $a_w>0$ with $b_w=0$. The positive part of
$a_w-Nb_w$ is a convex test that detects this event and uses only
$N$ trials on a row.

\begin{prop}[Neighbour mass]\label{nearmass}
Given rational $0<\alpha<1$, take $W$ as above for the rectangle
$\{0,\ldots,D-1\}\times\{0,\ldots,k-1\}$ at density $\alpha$.
Put $L=\lceil W^2/\alpha\rceil$, $N=WL$. For every word $w$,
\begin{equation}\label{neighineq}
 \int (a_w-Nb_w)_+\,d\Pi\ \le\ \alpha+W^2/L\ \le\ 2\alpha.
\end{equation}
The same assertion applies to any sublist of two or more sites with
the parameters of that sublist.
\end{prop}
\begin{proof}
Take $f_j(a)=X_j(a)$ from \Prop{transferprop}.
Conditionally on $\I_S$, each $U(y,s)$ has law $p_s=p(Q^s X)$.
The subtraction of the smallest slope only translates all the time
indices by a common amount on each row.

Let $Z$ be the proportion of points $(x,s)\in[W]^2$ at which
$U(x,s)=w$ and no $U(y,s)$ with $y\in[N]$ is a neighbour of $w$.
For each such candidate point, the conditional probability of these
requirements is at least
$(a_w(p_s)-N b_w(p_s))_+$ by the union bound. Applying
\eqref{transferineq} to this convex function and averaging gives
\[
       \int (a_w-Nb_w)_+\,d\Pi\le \E_\nu Z .
\]
If $Z\ge\alpha$, the retained points contain \eqref{rectangle},
where $x_0\le W$ and $1\le h<W$ since the rectangle has height
at least two. We have $x_0+h(L-1)\le WL$, so \Lem{rect} forces
$X_0$ to be constant along a progression of length $L$. For fixed
$x_0,h$ we have, by \eqref{ortho},
\[
 \E_\nu\left|\sum_{u=0}^{L-1} X_0(x_0+hu)\right|^2=L .
\]
The probability of constancy is at most $1/L$. There are at most
$W^2$ choices for $x_0,h$, and the first row $s_0$ does not enter
because $d_0=0$. Hence $\E_\nu Z\le\alpha+W^2/L$. Projection uses
the same argument after reordering the retained sites.
\end{proof}

On $\{b_w=0\}$ the integrand in \eqref{neighineq} equals $a_w$.
Letting $\alpha$ decrease to zero proves the neighbour assertion
simultaneously for all words in all the finitely many projections.
The same proof gives \eqref{neighineq} and this conclusion for $\Lambda$
by the second inequality of \eqref{transferineq}.

\subsection{Counting the words}
\begin{lemma}\label{graph}
Suppose $A\subseteq\A^K$ projects onto the full square on each pair of
sites. If the projection onto each set of at least two sites, including
$K$ itself, has no isolated vertex in its Hamming graph, then $|A|\ge 2k$.
\end{lemma}
\begin{proof}
For $k=2$ this is the square hypothesis. Let $k\ge3$ and put $v=|A|$.
Every connected component has at least three vertices. Indeed, if an
edge in direction $i$ formed a component, its image after deleting
$i$ would be isolated. Both lifts of the image are present, so a
neighbour in the projection would meet one of them upstairs.

Let $E_i$ count edges of direction $i$, and let $\pi_i$ delete site $i$.
The fibres have size one or two, whence by induction
\[
 E_i=v-|\pi_i A|\le v-(2k-2).
\]
If $v\le2k-2$, no edge is possible. If $v=2k-1$, each direction is used
at most once. A cycle uses every direction on it an even number of times,
so the graph is a forest. With $e\le k$ edges it has $v-e$ components.
Then $v\ge3(v-e)$, or $4k-2=2v\le3e\le3k$, impossible for $k\ge3$.
\end{proof}

Balanced marginals on two sites give equal masses at opposite vertices.
A diagonal by itself would have isolated vertices, hence the whole square
occurs. By \Cor{balance} and \Prop{nearmass}, \Lem{graph} applies
to the support of $\rho$ and to every projected support of dimension at
least two, almost surely.

\subsection{A lower bound for the \texorpdfstring{$2k$}{2k}-th largest mass}
We finish \Thm{wordth} by retaining only sufficiently heavy words.
There are $R=3^k-1-2k$ pairs $(F,w)$ consisting of a sublist of at
least two sites and a word on it. Put $C=(2k-1)R$ and $\tau_0=2^{-k}$.
For $l=0,\ldots,2k-2$, apply \Prop{nearmass} to all the pairs with
\[
   \alpha_l=\frac{\ep\tau_l}{4C},\qquad
   N_l=\max_{F,w}N(F,w,\alpha_l),\qquad
   \tau_{l+1}=\frac{\tau_l}{2^{k+2}N_l}.
\]
Increasing $N$ only decreases the test in \eqref{neighineq}. For each
pair the event
\[
 a_w(\rho_F)\ge\tau_l,\qquad
 b_w(\rho_F)\le\tau_l/(2N_l)
\]
has probability at most $4\alpha_l/\tau_l=\ep/C$. Discard all these
events at total cost at most $\ep$, and also the null set of unbalanced
laws.

If $p_{(2k)}(\rho)<\tau_{2k-1}$, the nested sets
$A_l=\{w:\rho(w)\ge\tau_l\}$, $0\le l\le2k-1$, have sizes
between $1$ and $2k-1$. Thus $A_l=A_{l+1}$ for some $l$.
The total mass outside $A_l$ is at most
$2^k\tau_{l+1}<\tau_l/(2N_l)$. Each word in a projection of $A_l$
has mass at least $\tau_l$ in that marginal, so some neighbour must
also belong to the projection whenever at least two sites are retained.
On two sites the opposite word has equal mass and must likewise be in
the projection, since the total outside mass is too small to supply it.
Consequently these projections are full squares. \Lem{graph} now
contradicts $|A_l|<2k$.

We have proved $\Pi\{p_{(2k)}<\tau_{2k-1}\}\le\ep$ for every limit
$\Pi$. The ordered mass $p_{(2k)}$ is continuous. Along a subsequence
realising the limsup, take a further weak limit and apply the closed-set
inequality to $\{p_{(2k)}\le\tau_{2k-1}/2\}$. This gives
\eqref{masslim} with $\delta=\tau_{2k-1}/2$. The rectangle width
depends on the offsets.

\section{Prescribing the site that changes}\label{pred}

Fix the site $i$ and return to the original indices $r_j$. Now a
neighbour in the wrong direction is of no use. Our aim is to make
\emph{all} the visible signs repeat after a common displacement. We
shall do this at two positions at once. If a table predicts the hidden
sign exactly, the two returns force a rule for its next value from its
own past.

\subsection{Giving each visible site its own coordinate}
Set $m=k-1$ and define
\[
 d_j=r_j-r_i\quad(j\ne i),\qquad
 D=\lcm_{j\ne i}|d_j|,\qquad c_j=D/d_j .
\]
Here the $d_j$ may have either sign and none is zero. For
$q=(q_j)_{j\ne i}\in[W]^m$ and $1\le x\le N$ write
\begin{equation}\label{cornerdef}
 s(q)=\sum_{j\ne i}c_jq_j,\qquad
 a(x)=X_i(Dx),\qquad B_j(x,q)=X_j(Dx+d_j s(q)).
\end{equation}
Let $B(x,q)$ be the vector of the $m$ visible signs. With $\mathbf e_j$
the corresponding unit vector, we have
\begin{equation}\label{return}
 B_j(x-h,q)=B_j(x,q-h\mathbf e_j),
\end{equation}
whenever the arguments are in range. This identity is the reason for
the signed coefficients $c_j$.

For example, the list \eqref{four} has $r=(0,3,1,2)$. Hide
$\lambda(3n+1)$. In the order of the three remaining columns the
differences are $(-1,2,1)$, so $D=2$ and the linear form in their three
grid coordinates is $-2q_1+q_2+2q_3$ after numbering them from one.
Subtracting $h$ in the first coordinate adds $2h$ to the slope and
moves the first visible sign back by $2h$ in time. The other coordinates
give the same time displacement for their respective signs.

Call $q$ \emph{exact} if there exists a table $P_q$ with
\[
     a(x)=P_q(B(x,q))\qquad(1\le x\le N).
\]
The table is fixed across these $N$ positions and can vary with $q$.
Let $Z$ be the proportion of exact $q$ in $[W]^m$. Some grid points
may give the same slope.

\begin{lemma}\label{exact}
For the array of \Prop{transferprop},
\begin{equation}\label{exactineq}
   \int (1-Ne_i(\rho))_+\,d\Pi(\rho)\le \E_\nu Z.
\end{equation}
\end{lemma}
\begin{proof}
For fixed $q$ the conditional law given $\I_S$ of the full word with
entries $a(x),B(x,q)$ in their original positions is $p(Q^{s(q)}X)$
for every $x$. Indeed the common translation is $Dx-r_i s(q)$.
Choose the optimal table for this conditional law, resolving ties by
a fixed ordering. This $\I_S$-measurable table has conditional expected
error count $N e_i(p(Q^{s(q)}X))$. By the union bound the conditional probability of exactness is at least
$(1-Ne_i(p(Q^{s(q)}X)))_+$. Apply \eqref{transferineq} to the convex
test $(1-Ne_i)_+$ and average over $q$.
\end{proof}

\subsection{Two positions and one return time}
For rational $0<\alpha<1$ choose $W$ by the density theorem at the
start of \Sect{neigh} for the configuration
$\{0\}\cup\{-\mathbf e_j:j\ne i\}$ at density $\alpha/4^m$.
Only $k$ and $\alpha$ enter this choice.

\begin{lemma}\label{finitepast}
If $Z\ge\alpha$, then the preceding $W$ signs of $a$ determine its
next sign throughout $W<x\le N$.
\end{lemma}
\begin{proof}
Take $x,y>W$ in $[N]$ with identical preceding $W$ signs.
Colour the exact grid points by the pair $(B(x,q),B(y,q))$.
One class has density at least $\alpha/4^m$ in the whole grid.
It contains $q$ and $q-h\mathbf e_j$ for every $j\ne i$ with a
common $1\le h<W$. For each visible site, \eqref{return} gives
\[
  B_j(x-h,q)=B_j(x,q-h\mathbf e_j)=B_j(x,q),
\]
and the same holds at $y$. Only the table at the vertex $q$ is used.
Its exactness gives
\[
        a(x)=a(x-h)=a(y-h)=a(y).
\]
The middle equality uses the common past. The choice of $q,h$ may
depend on $x,y$.
\end{proof}

\subsection{Ruling out all short periods at once}
Put
\begin{equation}\label{constants}
    P=2^W,\qquad B=P(P+1)/2,\qquad
    T=\lceil B/\alpha\rceil,\qquad N=W+P+T .
\end{equation}
We now use the finite-state argument for a unique right extension
from the proof of \cite[Proposition~2.9(i)]{MRT}.
If $Z\ge\alpha$, extend the next-sign rule of \Lem{finitepast}
arbitrarily to contexts that did not occur. Shifting the context by
one and appending the next sign defines a map on $P$ states. Among
the $P+1$ contexts preceding positions $W+1,\ldots,W+P+1$ there is
a repeat. From the first of the equal states the orbit follows a cycle
of length at most $P$. The final $T$ signs are therefore periodic with
some period at most $P$.

Let $E\subseteq\R^T$ be the sum of the subspaces of vectors of periods
$1,\ldots,P$. The subspace for period $p$ has dimension at most $p$,
so the orthogonal projection $\mathcal P_E$ has rank at most $B$.
For the column vector $Y$ of the last $T$ signs, \eqref{ortho} gives
\[
  \E_\nu YY^{\mathsf T}=I_T,\qquad
  \E_\nu\norm{\mathcal P_E Y}_2^2=\tr(\mathcal P_E)\le B .
\]
On $\{Z\ge\alpha\}$ the squared norm equals $T$. Since $0\le Z\le1$,
\Lem{exact} now yields
\begin{equation}\label{predineq}
 \int(1-Ne_i)_+\,d\Pi\le \E_\nu Z\le\alpha+B/T\le2\alpha.
\end{equation}

\begin{proof}[Proof of \Thm{predth}]
Take $\alpha=\ep/(4k)$ and use \eqref{constants} with the same $W$
for all $i$. The indicator of $\{\min_i e_i\le1/(2N)\}$ is bounded by
the continuous function $2\sum_i(1-Ne_i)_+$. Its integral under any
limit $\Pi$ is at most $4k\alpha$ by \eqref{predineq}. Applying this
majorant along a subsequence realising the limsup proves \eqref{predlim}.
The same majorant bounds the indicator of zero error in the limit.
Letting $\ep$ decrease to zero proves the almost sure assertion.
\end{proof}

\subhead{Original ergodic components}
By \eqref{transferineq}, the bound in \eqref{exactineq} holds also
with $\Lambda$ in place of $\Pi$. Thus \eqref{predineq} and the same
majorant give $\Lambda\{\min_i e_i\le1/(2N)\}\le\ep$. In particular
$e_i>0$ for every $i$ almost surely under $\Lambda$.

\subhead{The role of the coefficients}
The coefficients determine the times read in \eqref{cornerdef}, but
the dimension estimate only uses their distinctness along the target
sequence. For $\ep=1/2$, \eqref{predlim} gives, in particular,
\begin{equation}\label{matched}
 \liminf_I\sum_J\frac{H_J}{H_I}\,2\min_i e_i(\rho_J)
                   \ge \frac1{2N(k,1/2)}.
\end{equation}
This matches rows while preserving each visible entry separately.

For comparison, suppose one predicts $\lambda(n)$ from a subset of
$\lambda(n-d)$, $1\le d\le D$. In the marked limit of \eqref{marked}
the optimal table for the label $R$ is invariant under translation.
One can start directly with $P=2^D$ states, $B=P(P+1)/2$ and $N=P+T$
for any positive integer $T$. Conditional on a label of error at most
$1/(2N)$, the table is correct for $N$ successive steps with probability
at least $1/2$, by stationarity and the union bound. After $P$ steps
the final $T$ predicted signs then lie in the same sum of periodic
subspaces as above. The unconditional second moment matrix of the true
signs is the identity by \cite[Theorem~1.2]{Tao}, giving an upper bound
$2B/T$ for the probability of such labels. This argument depends on
the radius $D$. The corner in \Lem{finitepast} supplies a memory
bound even for an interior target and arbitrarily spaced affine forms.

\section{Nearby pairs and the size of the support}\label{conseq}
\subsection{Disjoint pairs in ordinary prefixes}
There is a consequence for unweighted observations. Here we can
require an actual pairing of integers without splitting their mass.

\begin{cor}\label{prefix}
For a fixed list \eqref{forms}, there exist an integer $H$ and $c>0$
such that for every sufficiently large $X$ and every site $i$ there
are at least $cX$ disjoint pairs $1\le n<n'\le X$ with $n'-n<H$,
$A_i(n')=-A_i(n)$ and $A_j(n')=A_j(n)$ for every $j\ne i$.
The pairing may depend on $i$.
\end{cor}
\begin{proof}
Suppose this fails. For each integer $m$ choose arbitrarily large
$X_m$, say $X_m\ge m^2$, and a site for which fewer than $X_m/m$
such pairs can be made with $H=m$. Split the prefix into blocks of
length $m$ with a possible final fragment. In each block, pair each
minority row in a context with a distinct majority row. This gives
as many pairs as the number of errors of the best unweighted tables,
so these tables make fewer than $X_m/m$ errors in total.

As in the proof of \cite[Corollary~7.2]{TT}, pass to a terminal
window. Restrict to $I_m=(X_m/\sqrt m,X_m]$ and retain the same tables.
Their conditional harmonic errors averaged with the block weights
sum to at most $1/(\sqrt m\,H_{I_m})$. The distance-$d$ boundary
mass for fixed $d$ is $O_d(1/m+\sqrt m/X_m)$ by the residue class
estimate in \Sect{intro}. Since $H_{I_m}\to\infty$, the bound on
the errors contradicts \eqref{matched}.
\end{proof}

\subsection{Two sequences differing only at the origin}
A logarithmic limit law of the shifts of $\lambda$ is any weak limit
of the distributions of $(\lambda(n+h))_{h\in\Z}$ under $\mu_I$.

\begin{cor}\label{support}
In almost every ergodic component of any such limit law, the support
contains two sequences agreeing at every coordinate except zero.
\end{cor}
\begin{proof}
Fix such a limit and the subsequence defining it. For each $m\ge1$
take the forms $n+j$, $-m\le j\le m$, with the whole window as a
single block. The vector process is obtained from the scalar one by
reading its translates, and the coordinate at offset zero recovers
the scalar process. Thus the distribution $\Lambda$ of \Prop{transferprop}
is precisely the distribution of the $[-m,m]$ word laws in the ergodic
components of the scalar process.

By \eqref{predineq} and its extension to $\Lambda$, the optimal error
at zero is positive in almost every component. Intersect these
full-measure sets over all $m$. In one such component, for each $m$
choose two support points realising positive cylinders with the same
context and opposite central signs. Order the points by
their central signs. Compactness gives a convergent subsequence of
pairs as $m\to\infty$. Its limit belongs to the support squared and has
the claimed property.
\end{proof}
In the terminology of Elishco and Barg \cite[Definition~I.1]{EB}, the
support fails to be $(1,\ell)$-recoverable for every finite $\ell$.
The two points may have zero mass. The argument gives no positive
lower bound on the error given all other coordinates.

There is a partial implication from the conditional sign law in
\cite[Theorem~2.1]{pairs}. Let $H_j$ be the conditional mean of sign
$j$ given the Pinsker factor. The field $(H_j)_{j\in\Z}$ generates this
factor, which contains the invariant $\sigma$-field, and the signs are
conditionally independent given the field. Thus in
almost every component $\omega$, even with the field and the visible
neighbours available, the mean optimal error is
$\E_\omega[(1-|H_0|)/2]$. Where this is positive, it already gives
the finite-radius conclusion by discarding information. The argument
above also covers components on which $|H_0|=1$ almost surely.

\subsection{A rotation with exactly \texorpdfstring{$2k$}{2k} words}\label{model}
Maximal pattern complexity counts the largest number of words seen
by translating a set of $k$ positions, maximised over such sets. For a sequence that is
not eventually periodic this maximum is at least $2k$ by Kamae and
Zamboni \cite{KZ}. Simple circle rotation codings attain it, as
explained by Le, Pavlov and Schlortt \cite[Theorem~2.7 and
Lemma~2.10]{LPS}. Our lower bound holds for each prescribed list,
without maximising over positions.

The abstract array properties and comparison in \Prop{transferprop}
permit equality for every fixed list. We use the semicircle example of Tao \cite{blog},
in the affine form of \cite[Section~4.1]{rotation}. For the broader
question of obstructions from dynamical models see
\cite[Theorems~1.5--1.6]{Sawin}.

Write $g(u)=2\ind_{[0,1/2)}(u)-1$ on $\T=\R/\Z$.
For independent Haar variables $u,z,\theta\in\T$ take
\[
 X_j(h)=\lambda(a_j)\,g(u+r_jz+h\theta).
\]
The maps $S,Q$ add $\theta$ to $u,z$, respectively, and dilation
multiplies $\theta$ by an integer. These preserve the joint law.
For fixed $j$, two different times give a pair of independent Haar
phases by surjectivity of the corresponding torus map, proving
\eqref{ortho}. For almost every $\theta$, time averages integrate over
$u$ at fixed $z$ by irrational rotation. Thus $p(X)$ equals the law
$\rho_z$ obtained by varying $u$ at time zero. Taking both $\Pi$ and $\Lambda$ to be the distribution of $\rho_z$
in this model gives equality in \eqref{transferineq}.

For almost every $z$ there are $2k$ distinct endpoints of the translated
semicircles. On one half-turn every site changes once, then the order
repeats. A nonempty proper segment of the cyclic list of changes cannot
restore the initial word. Either the segment or its complement has
length at most $k$ and consists of distinct sites. The $2k$ arcs
therefore give $2k$ different words.

At three sites we obtain $000,100,110,111,011,001$ up to permutations
and flips of the bits. Every direction occurs, yet changing the middle
bit of $000$ would give the absent word $010$.

For \eqref{four} the slope signs cancel and the offsets reorder to
$0,1,2,3$. With $t=2z\bmod 1$, the conditional product mean is
\[
 R(t)=\int_0^1(-1)^{\sum_{j=0}^3\lfloor y+jt\rfloor}\,dy .
\]
Indeed, put $y=2u\bmod 1$ and use that both $4$ and $\sum_{j=0}^3j$
are even. Reversing the step gives $R(1-t)=R(t)$.
On $0\le t\le1/3$ the three cuts occur in order
$1-3t,1-2t,1-t$, and on $1/3<t\le1/2$ in order
$1-2t,1-t,2-3t$. Adding the alternating lengths, with initial sign
negative on the second interval, gives
\[
 R(t)=
 \begin{cases}
 1-4t & (0\le t\le1/3),\\
 8t-3 & (1/3\le t\le1/2).
 \end{cases}
\]
Hence $\int_0^1 R(t)\,dt=1/3$, as in \cite[(4.1)]{rotation}.
The array satisfies the comparison and orthogonality properties even
with this bias. We make no claim that its law occurs for Liouville.

\section{Two-site errors and matching with a fixed product}\label{product}
For \eqref{four} put $C=\prod_{j=0}^3 A_j$ and
$B_i=\prod_{j\ne i}A_j$. Consider pairs with opposite $A_i$ and
equal $B_i$. Such pairs may change two visible entries. Let $m_i(J)$
be the maximum fraction of the harmonic mass of $J$ that can be used
as endpoints of these pairs, allowing fractional matching.

\begin{prop}\label{sixth}
For the four forms in \eqref{four} one has
\begin{equation}\label{localquart}
 \limsup_I\sum_J\frac{H_J}{H_I}\,|\langle C\rangle_J|\le\frac56,
 \qquad
 \liminf_I\sum_J\frac{H_J}{H_I}\min_i m_i(J)\ge\frac16.
\end{equation}
\end{prop}
\subhead{Which entries stay fixed}
The mass $2e_i(\rho_J)$ from \eqref{risk} is at most $m_i(J)$.
The distinction already appears for the majority example of
\Sect{seven}. Let the hidden sign be the majority of three independent
fair signs. It is determined by the visible triple, so the strict matched
mass is zero. Within each product class the hidden sign splits in the
ratio $3:1$, so preserving just the product allows half the total mass
to be matched. This example concerns arbitrary laws on the cube.

\subsection{The distribution of a local pair correlation}
\begin{lemma}\label{pairlemma}
For two forms as in \eqref{forms} and any continuous convex
$\phi:[-1,1]\to\R$,
\begin{equation}\label{pairineq}
 \limsup_I\sum_J\frac{H_J}{H_I}\,
    \phi(\langle A_0A_1\rangle_J)\le\frac12\int_{-1}^1\phi(u)\,du .
\end{equation}
\end{lemma}
\begin{proof}
Take any subsequence with limit $\Pi$. Use the dilation-invariant law
from \Prop{transferprop} with $\Phi(\rho)=\phi(\sum_w w_0w_1\rho(w))$.
Put $d=r_1-r_0\ne0$, $f(X)=X_0(0)$ and $g(X)=X_1(0)$.
Write $\nu=\int\nu_\xi\,d\kappa(\xi)$ for the $S$-ergodic decomposition.
Equation \eqref{transferineq}, with a common time translation $-r_0s$,
bounds $\int\Phi\,d\Pi$ and $\int\Phi\,d\Lambda$ by
\begin{equation}\label{averagepair}
 \int\frac1H\sum_{s=1}^H
 \phi\left(\int f\,g\circ S^{ds}\,d\nu_\xi\right)\,d\kappa(\xi)
 \qquad(H\ge1).
\end{equation}
This averaging integrates over components. Individual components need
not be invariant under $Q$.

The process with alphabet $\A^2$ is strongly stationary because its
coordinate algebra generates and its law is dilation invariant.
By Frantzikinakis \cite[Theorem~6.6]{SS}, almost every component is
a product of a Bernoulli system and a totally ergodic pro-nilsystem,
hence is totally ergodic. Fix such a component with $f,g$ centred as
in \Cor{balance}. On its Kronecker factor, the factor generated by
eigenfunctions, $S$ is an ergodic rotation by $\gamma$ on a compact
metrizable abelian group $G$. Total ergodicity implies connectedness
since no nontrivial character has finite order. Rotation by $d\gamma$
is still ergodic.

Write $f_0,g_0$ for the projections onto that factor. They are centred
and bounded in absolute value by one. The component correlation equals
\[
 R(ds\gamma)+u_s,\qquad
 R(z)=\int_G f_0(x)g_0(x+z)\,dx,\qquad
 \frac1H\sum_{s\le H}|u_s|^2\longrightarrow0 .
\]
Indeed, the cross terms vanish by orthogonality. The residual correlation
is a Fourier coefficient of an atomless complex spectral measure
pushed forward by multiplication by $d$ on the circle. This image is
atomless since fibres are finite. The mean square tends to zero by
integrating the geometric averages against the measure and its conjugate,
as the diagonal has product measure zero. Continuity of translations in
$L^2$ makes $R$ continuous. By uniform continuity of $\phi$ and
equidistribution of $ds\gamma$, the inner average in \eqref{averagepair}
tends to $\int_G\phi(R(z))\,dz$.

We compare this last integral with the uniform distribution on $[-1,1]$.
Write $p=(1+f_0)/2$, $q=(1+g_0)/2$ and $\widetilde p(x)=p(-x)$,
so that $R=4\widetilde p*q-1$. Given a measurable set $E\subseteq G$
of Haar measure $t$, apply the functional Riesz--Sobolev inequality of
Christ and Iliopoulou \cite[Theorem~1.5, (1.18)]{CI} directly to
$\widetilde p,q,\ind_E$. They take values in $[0,1]$ and have integrals
$1/2,1/2,t$ for normalised Haar measure. The comparison on the circle
uses centred intervals of these lengths. The convolution of the first
two indicators is $1/2-|z|$ for $|z|\le1/2$, giving
\[
 \int_E R\le \int_{-t/2}^{t/2}(1-4|z|)\,dz=t-t^2.
\]
For truncated convolutions of indicators see \cite[Theorem~1.1]{Kneser}.
For autocorrelations of real profiles see \cite[Lemmas~2.2--2.3]{profiles}.
Taking $E=\{R>b\}$ yields for $-1\le b\le1$
\[
 \int_G (R-b)_+\le \max_{0\le t\le1}(t-t^2-bt)
       =\frac{(1-b)^2}{4}=\frac12\int_{-1}^1(u-b)_+\,du .
\]
Both means vanish. Continuous convex functions are uniform limits
of convex piecewise linear functions, each a sum of an affine function
and nonnegative multiples of these positive parts. This proves the
comparison in each component. Bounded convergence in
\eqref{averagepair} gives the bound for every limit. Taking a
subsequence realising the limsup proves \eqref{pairineq}.
\end{proof}

\subsection{From correlation to the four word masses}
\begin{proof}[Proof of \Thm{twoth}]
For any subsequential limit $\Pi$, \Lem{pairlemma} gives the convex
comparison by continuity. By \Cor{balance}, for $\Pi$-almost every
$\rho$ the two marginals are balanced. Writing $c=c(\rho)$, we have
\[
  \rho(a,b)=\frac{1+ab\,c}{4},\qquad
  e_0=e_1=e_*=\frac{1-|c|}{2},\qquad
  p_{(4)}=\frac{1-|c|}{4}.
\]
These identities concern the limit laws. Finite blocks can have
unbalanced marginals. The test $|c|$ gives $\int |c|\,d\Pi\le1/2$,
so $\int e_*\,d\Pi\ge1/4$. Continuity of $e_*$ gives the first
inequality of \eqref{pairbounds}.

For $0<t\le1/4$ put $b=1-4t$. On $\{e_*\le t\}$ one has
$|c|\ge1-2t$, so the convex function $(|c|-b)_+$ is at least $2t$.
It follows that
\[
 2t\,\Pi\{e_*\le t\}\le\int (|c|-b)_+\,d\Pi
   \le \int_0^1 (u-b)_+\,du=\frac{(1-b)^2}{2}=8t^2.
\]
Thus $\Pi\{e_*\le t\}\le4t$. Since $p_{(4)}=e_*/2$ almost surely,
taking $t=\ep/4$ gives $\Pi\{p_{(4)}\le\ep/8\}\le\ep$.
Both sublevel sets are closed in $\Delta_K$. In each case, take a
subsequence realising the limsup of the block weight and then a weakly
convergent subsequence. The closed-set inequality gives the stated
bounds with the stated non-strict inequalities.
\end{proof}

\subhead{Sharpness under the convex comparison}
In \Sect{model} with $k=2$, the relative phase $z'=(r_1-r_0)z$ is
uniform on $\T$. The correlation is
$\lambda(a_0)\lambda(a_1)(1-4\|z'\|_{\T})$, where the norm denotes
distance to the nearest integer. Indeed the semicircles disagree on
a set of length $2\|z'\|_{\T}$ before the fixed sign changes. Thus
$c$ is uniform on $[-1,1]$ and the mean of $e_*$ is $1/4$.

For the tail bound fix $t$ and keep this uniform correlation law for
$\Lambda$. To form $\Pi$, replace each end interval of length $4t$ by
its barycentre, leaving the middle unchanged. The two atoms are at
$\pm(1-2t)$ and have total probability $4t$. They account for exactly
the event $e_*\le t$. The balanced word law is affine in $c$, so
Jensen's inequality preserves \eqref{transferineq} for every convex
test of the full law. These examples establish sharpness under the
abstract comparison alone. They give no equality case for Liouville blocks.

\subsection{The even and odd descendants}
\begin{proof}[Proof of \Prop{sixth}]
Let $s(n)$ be the sign of the mean of $C$ on the block of $n$, with
ties and values outside $I$ assigned $+1$. Put $E(n)=\ind_{\{C(n)\ne s(n)\}}$
for positive $n$. Then
\[
 \V_I=\sum_J\frac{H_J}{H_I}|\langle C\rangle_J|
      =\langle sC\rangle_I=1-2\langle E\rangle_I .
\]
The dyadic identity of \cite[equation~(2.2)]{quartic} reads
\begin{equation}\label{desc}
 C(n)C(2n)C(2n+1)=\lambda(6n+1)\lambda(6n+5)=:\eta(n).
\end{equation}
Indeed, $C(2n)$ contains $\lambda(2n)=-\lambda(n)$ and
$\lambda(6n+2)=-\lambda(3n+1)$. The odd descendant supplies the
analogous two signs at $n+1$ and $3n+2$, and the two copies of
$\lambda(2n+1)$ cancel.

We apply \eqref{desc} with the block-dependent sign $s$. The harmonic
mean of $\ind_{\{s(2n)\ne s(2n+1)\}}$ is $o(1)$.
A change lies at a block boundary or at an endpoint, and the weight
$1/n$ there is at most a constant times the boundary weight.
Also
\[
 \langle E(2n)+E(2n+1)\rangle_I
   =\frac{2}{H_I}\sum_{2U<m\le2V}\frac{E(m)}m+o(1)
   =1-\V_I+o(1).
\]
The first step combines the two parities, with a summable weight error
and bounded endpoint errors. The intervals $(2U,2V]$ and $I$ differ
by bounded harmonic mass. If both descendants are correctly predicted
and have the same block sign, \eqref{desc} gives $C(n)=\eta(n)$.
In every other case the cost of replacement is at most two. Therefore
\[
 \V_I\le\langle s\eta\rangle_I+2(1-\V_I)+o(1)
 \le \sum_J\frac{H_J}{H_I}|\langle\eta\rangle_J|+2(1-\V_I)+o(1).
\]
Use \Lem{pairlemma} with $\phi(u)=|u|$ on $6n+1,6n+5$ to obtain
$3\limsup_I\V_I\le 1/2+2$.

Within each class $B_i=b$ the unmatched mass is the absolute signed
imbalance. Thus
\[
 1-m_i(J)=\sum_{b=\pm1}|\langle A_i\ind_{\{B_i=b\}}\rangle_J|
   =\max\big\{|\langle A_i\rangle_J|,|\langle C\rangle_J|\big\},
\]
using $(|x+y|+|x-y|)/2=\max(|x|,|y|)$. By \Cor{balance} the
weighted average of $\max_i|\langle A_i\rangle_J|$ tends to zero,
since this continuous statistic vanishes in every limit. The second
bound in \eqref{localquart} follows.
\end{proof}

The bound below $1/2$ in \cite{quartic} concerns the absolute value
of the whole-window mean. In \eqref{localquart} the absolute value
is taken within each block before averaging, so cancellation between
blocks cannot improve the bound. The $1/6$ conclusion only preserves
the visible product. Vanishing of the global quartic correlation
remains open.

\Needspace{10\baselineskip}
\pdfbookmark[1]{Assistance and verification}{assistance}
\section*{Assistance and verification}
OpenAI language models assisted substantially with the research and
writing. The earlier work \cite{quartic} records assistance from GPT-5.6
Sol, GPT-6 Astra Pro and Codex. For this paper, OpenAI Codex (GPT-6)
assisted with the proofs, literature searches, English text, figure,
finite checks and preparation of the files. The accompanying code tests
finite examples and identities. The proofs do not depend on these
computations. No formal verification or independent human review is
claimed.

\begingroup
\small\raggedright
\Needspace{8\baselineskip}
\pdfbookmark[1]{References}{refs}

\endgroup

\end{document}